\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,textwidth=6.12in,textheight=9.32in,centering]{geometry}
\usepackage{url}
\usepackage{ifpdf}
\ifpdf
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Pointwise Divergence of the Unitary Trotter Product Formula for Form Sums},
  pdfauthor={Daniel Kmita and Carlos Lizama},hidelinks}
\else
\newcommand{\href}[2]{#2}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\HH}{\mathcal H}
\newcommand{\Dom}{\mathcal D}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\fsum}{\mathbin{\dotplus}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\title[Pointwise Divergence of Unitary Trotter Products]
      {Pointwise Divergence of the Unitary Trotter Product Formula for Form Sums}
\author{Daniel Kmita}
\thanks{Daniel Kmita, Departamento de Matem\'atica, Universidade Federal
de Santa Catarina, Florian\'opolis, Brazil.
\href{mailto:danieljkm77@gmail.com}{danieljkm77@gmail.com}.}
\author{Carlos Lizama}
\thanks{Carlos Lizama (corresponding author), Departamento de
Matem\'atica y Ciencia de la Computaci\'on, Universidad de Santiago de
Chile, Santiago, Chile.
\href{mailto:carlos.lizama@usach.cl}{carlos.lizama@usach.cl}.}
\date{}


\begin{document}
\begin{abstract}
We show that a dense intersection of form domains does not guarantee
pointwise convergence in the unitary Trotter product formula, answering
a long-standing question of Johnson and Lapidus. Under this hypothesis,
convergence in mean square on bounded time intervals is known.
We construct two nonnegative self-adjoint Hamiltonians with identical
form domains. For a fixed eigenvector of their form sum, even the
predicted survival probability has no limit at any nonzero time.
At \(t=1\) it has both zero and one as limit points, although the
exact probability is one. For each \(t\ne0\), weak convergence holds
exactly on the orthogonal complement of this eigenvector, which is
the closure of the domain of the operator sum. On this subspace
convergence is strong and locally uniform in time. A single subsequence
recovers the exact evolution in this sense on the whole Hilbert space.
The example also shows that a common dense form domain for all pulse
conjugates is insufficient for uniform dynamical decoupling. The
failure can be detected by measuring a single qubit.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:problem}

A quantum system is prepared in a stationary state. What is the
probability of finding it in the same state one unit of time later?
The exact answer is one. Now suppose the Hamiltonian has two parts. To approximate the evolution, we let each part act in turn
for a time \(1/n\) and repeat the pair \(n\) times. In our example
this Trotter approximation predicts a probability tending to zero
along a sequence \(n_j\to\infty\). Divide the same time interval into
\(n_j+1\) equal steps and the prediction exceeds \(97\%\) for all
sufficiently large \(j\).

This discrepancy settles a question that Lapidus listed as open in
1984~\cite[Problem~11]{Lapidus84} and that Johnson and Lapidus later
recorded as Problem~11.3.9~\cite{JL}. Does the unitary Trotter product
formula hold for two nonnegative Hamiltonians if both energies are
finite on a common dense set? We show that it can fail at every
nonzero time for one and the same stationary state, even when the
two form domains coincide.

The question turns on what it means to add two Hamiltonians.
Let \(A\) and \(B\) be nonnegative self-adjoint operators on a
separable complex Hilbert space \(\HH\). The energy
\(\norm{A^{1/2}x}^2\) is finite precisely on the form domain
\(\Dom(A^{1/2})\). If \(V=\Dom(A^{1/2})\cap\Dom(B^{1/2})\)
is dense in \(\HH\), we can add the energies even when the operator
sum \(A+B\) is not densely defined. The closed form
\[
 c[x,y]=\ip{A^{1/2}x}{A^{1/2}y}+\ip{B^{1/2}x}{B^{1/2}y},
 \qquad x,y\in V,
\]
determines a unique nonnegative self-adjoint operator \(C\), the form
sum \(A\fsum B\).

For heat flow, Kato's theorem~\cite{Kato} gives strong convergence
of \((\e^{-tA/n}\e^{-tB/n})^n\) to \(\e^{-tC}\) for \(t\ge0\)
under this sole density assumption. For the unitary products
\(U_n(t)=(\e^{-\ii tA/n}\e^{-\ii tB/n})^n\), Trotter's
theorem~\cite{Trotter} gives convergence to \(\e^{-\ii tC}\) if
\(A+B\) is essentially self-adjoint on \(\Dom(A)\cap\Dom(B)\).
In that case \(C\) is the closure of \(A+B\).

Under this stronger hypothesis one can ask how fast the products
converge. Becker, Galke, van Luijk, and Salzmann~\cite[Theorem~3.6]{BGLS}
obtain a first-order bound under energy and commutator assumptions
that imply essential self-adjointness on a common core. For rotations,
Facchi, Perrini, and Viesti~\cite{FPV} show that convergence can be
arbitrarily slow. With only the density of \(V\), even convergence
at a fixed time was in question. Exner, Neidhardt, and Zagrebnov~\cite[p.~453]{ENZ}
trace the problem to a remark of Chernoff~\cite[p.~91]{Chernoff}.
In the formulation of Johnson and Lapidus, does one have
\begin{equation}\label{eq:question}
 \lim_{n\to\infty}\sup_{0\le t\le T}
       \norm{U_n(t)x-\e^{-\ii tC}x}=0
 \qquad(x\in\HH,\ T>0)?
\end{equation}
By the time Lapidus listed the problem, he had already shown that
the approximation succeeds on average. In~\cite[Proposition~3.2]{Choquet}
he proved convergence after integration against an \(L^1\) test function.
Exner, Neidhardt, and Zagrebnov~\cite[Lemma~2.1 and Theorem~2.2]{ENZ}
gave the equivalent mean-square formulation
\begin{equation}\label{eq:mean}
 \lim_{n\to\infty}\int_{-T}^{T}\norm{U_n(t)x-\e^{-\ii tC}x}^2\,dt=0
 \qquad(x\in\HH,\ T>0).
\end{equation}

How can the approximation then fail at every nonzero time? Fix a
state \(x\) and a tolerance \(\varepsilon>0\). By~\eqref{eq:mean},
the set of times in \([-T,T]\) at which the error exceeds
\(\varepsilon\) has measure tending to zero. Its location, however, can change
with \(n\). In our example we can fix the state \(u\) once and for
all. At each \(t\ne0\) the error for this state exceeds some
\(\varepsilon_t>0\) infinitely often.

The difficulty is to make this happen with two unitary factors and
two nonnegative Hamiltonians. In Goldstein's example of skew-adjoint
generators with no Lie sum~\cite[Example~2]{Goldstein}, the leading
terms of the Hamiltonians have opposite signs. Matolcsi and
Shvidkoy~\cite[Section~3.1]{MS} obtained divergence at \(t=1\) by
alternating a unitary evolution with a rank-one projection onto a
state of infinite form energy. Our construction keeps both factors
unitary and both energies finite on the initial state. It also
identifies exactly which initial states give convergence.

\begin{theorem}\label{thm:main}
There exist unitarily equivalent nonnegative self-adjoint operators
\(A,B\) on \(\ell^2(\mathbb N_0)\) satisfying
\begin{equation}\label{eq:fractional-domains}
 \Dom(A^s)=\Dom(B^s)\qquad(0<s<1)
\end{equation}
and a unit eigenvector \(u\) of \(C=A\fsum B\) with the following properties.
\begin{enumerate}
\item For each \(t\ne0\), the sequence \(U_n(t)x\) has a weak limit
exactly for \(x\in u^\perp\). On this subspace the products converge in
norm to \(\e^{-\ii tC}x\), locally uniformly in \(t\).
\item There is a sequence of integers \(k_j\to\infty\) such that for every
\(x\in\ell^2(\mathbb N_0)\) and every \(T>0\),
\[
 \lim_{j\to\infty}\sup_{|t|\le T}\norm{U_{k_j}(t)x-\e^{-\ii tC}x}=0 .
\]
\item At \(t=1\) there are integers \(n_j\to\infty\) for which
\[
 U_{n_j}(1)u\rightharpoonup0,\qquad
 \lim_{j\to\infty}\norm{U_{n_j}(1)u-\e^{-\ii C}u}=\sqrt{2}.
\]
\end{enumerate}
\end{theorem}

The subspace of convergence in part~(1) has a simple interpretation.
It is the closure of the domain of the operator sum. Indeed, Section~\ref{sec:operators} shows that
\(\overline{\Dom(A)\cap\Dom(B)}=u^\perp\). Both operators have compact
resolvent, and \(u\) belongs to both fractional domains for every
\(0<s<1\). At order one it belongs to neither domain.

Any nonzero component along \(u\), however small, prevents weak
convergence at every \(t\ne0\). Thus divergence occurs on an open
dense set of initial data. Yet the same sequence of step counts
\(k_j\) recovers the exact evolution for every state, uniformly on
each bounded time interval.

The exact evolution of \(u\) changes only its phase. Its survival
probability is one, yet the prediction
\(s_n(t)=\lvert\ip{U_n(t)u}{u}\rvert^2\) satisfies
\begin{equation}\label{eq:survival}
 \liminf_{n\to\infty}s_n(t)<\limsup_{n\to\infty}s_n(t)=1
 \qquad(t\ne0).
\end{equation}
At \(t=1\), parts~(2) and~(3) give \(s_{k_j}(1)\to1\) and
\(s_{n_j}(1)\to0\). For \(n_j+1\) steps,
\begin{equation}\label{eq:adjacent}
 \lim_{j\to\infty}s_{n_j+1}(1)
 =1-\frac{1}{5}\sin^2(\pi\sqrt{5}/2)=0.973736\ldots\,.
\end{equation}

Why should changing the number of steps by one matter so much?
It disrupts a resonance. Take \(A\) diagonal and \(B=JAJ\), where
\(J=2P_u-I\) is the reflection about the line spanned by \(u\)
and \(P_u\) projects orthogonally onto that line. Since \(J\)
interchanges the two energies, their sum is invariant under \(J\).
Hence \(C\) preserves the fixed line of \(J\), making \(u\) an
eigenvector. The same reflection enters the product at every step,
since \(U_n(t)=(\e^{-\ii tA/n}J)^{2n}\).

At \(t=1\) we choose a mode \(e_j\) of high energy \(\lambda_j\)
so that \(\e^{-\ii\lambda_j/n_j}\) is close to \(-1\).
This sign change supplies a second reflection. Two reflections in
a plane produce a rotation. After removal of a common phase, the
effect on \(u\) is, up to a vanishing error, a succession of
\(2n_j\) rotations through \(\pi/(4n_j)\) each. Together they make
a quarter turn, transferring almost the entire state to \(e_j\).
Changing the step count to \(n_j+1\) shifts the phase at each step
by only \(O(1/n_j)\). The accumulated shift accounts for the return
probability in~\eqref{eq:adjacent}.

This sensitivity to a single step is also what takes us from time
one to every nonzero time. For a given \(t>0\), the resonant step
count \(tn_j\) need not be an integer. Even when it is, the rotation
can bring the state back to its original line. We therefore try the
first two integers strictly above \(tn_j\). Section~\ref{sec:product}
shows that along a subsequence at least one of these choices transfers
a positive fraction of the probability to \(e_j\). This proves
\eqref{eq:survival} for positive times. Complex conjugation gives
the same conclusion for negative times.

The same resonance explains the role of a spectral cutoff.
Ichinose~\cite[Theorem~1 and Remark~2]{Ichinose} proved convergence
by replacing energies above \(n\delta/|t|\) with fixed constants
for \(0<\delta<\pi/2\). At \(t=1\) and \(n=n_j\), the cutoff
acts on the very mode that produces the rotation, since
\(\lambda_j\ge\pi n_j>\delta n_j\) by~\eqref{eq:recursion}.
It replaces a phase approaching \(-1\) by one approaching \(1\).
Ichinose asked whether the theorem extends to
\(\pi/2\le\delta\le\infty\). Our example settles the endpoint
\(\delta=\infty\) in the negative. In general the cutoff cannot be
removed. Another way to obtain convergence, due to
Lapidus~\cite{Lapidus}, is to replace the exponentials by imaginary
resolvents (see also~\cite[Chapter~13]{ZNI}).

What if we keep the exponentials and strengthen the domain
hypothesis? Inclusion of one form domain in the other is insufficient,
as our example already has equal domains. This answers the inclusion
question of Exner, Neidhardt,
and Zagrebnov~\cite[Section~5(ii)]{ENZ}, since
\(\phi(y)=\e^{-\ii y}\) is admissible by~\cite[Definition~4.1]{ENZ}
(\(\lvert\phi\rvert=1\), \(\phi(0)=1\), \(\phi'(+0)=-\ii\)).
Taking both holomorphic Kato functions to be \(z\mapsto\e^{-z}\),
with boundary value \(\phi\), also gives the counterexample requested
in~\cite[Section~5(iii)]{ENZ}.

Suppose now that the system we prepared in \(u\) is the environment
of a single qubit, and only the qubit is accessible. Can we still
detect the resonance? This question arises naturally in dynamical
decoupling, where one applies pulses to a qubit to isolate it from
its environment. For nonnegative Hamiltonians, Arenz, Burgarth,
Facchi, and Hillier~\cite[Problem~4.5]{ABFH} asked whether a dense
intersection of the form domains of all pulse conjugates characterizes
uniform dynamical decoupling. We disprove the sufficiency of this
condition in Section~\ref{sec:qubit} with the Hamiltonian \(H=A\oplus B\). All its Pauli
conjugates have the same form domain.

Prepare the qubit in
\(\lvert+\rangle=(\lvert0\rangle+\lvert1\rangle)/\sqrt2\).
We arrange the pulses so that each block evolves for half a cycle
under \(A\) and half under \(B\). After \(n\) cycles in total time
\(t\), the probability of finding the qubit in \(\lvert+\rangle\)
is exactly \(s_n(-t/2)\). At \(t=2\) this is \(s_n(1)\).
The entire change from nearly zero to over \(97\%\) can therefore
be seen by measuring the qubit alone.

\smallskip
\noindent
After completing this work and submitting an earlier version for
publication, we became aware of an independently obtained preprint
by X.~Peng~\cite{Peng}, which addresses related questions concerning
the unitary Trotter product formula.

\section{The operators and their fractional domains}\label{sec:operators}

Let \((e_j)_{j\geq0}\) be the standard orthonormal basis of
\(\HH=\ell^2(\mathbb N_0)\), and let
\(H_j=\operatorname{span}\{e_0,\ldots,e_j\}\). We take the inner
product to be linear in its first argument, so the orthogonal
projection onto the line spanned by a unit vector \(w\) is
\(P_w x=\ip{x}{w}w\). Set \(u_0=e_0\), \(m_0=\lambda_0=0\), and
\[
 n_1=4,\qquad n_{j+1}=n_j^3,\qquad \theta_j=\frac{\pi}{8n_j}.
\]
For \(j\ge1\), define
\begin{equation}\label{eq:recursion}
 \begin{aligned}
 \lambda_j&=\pi n_j+m_{j-1},\\
 u_j&=\cos(\theta_j)u_{j-1}+\sin(\theta_j)e_j,\\
 m_j&=m_{j-1}+\pi n_j\sin^2\theta_j .
 \end{aligned}
\end{equation}
Let \(A\) be the nonnegative self-adjoint diagonal operator
\(Ae_j=\lambda_j e_j\) with domain
\[
 \Dom(A)=\left\{x\in\HH:\sum_{j\geq0}\lambda_j^2
                         |\ip{x}{e_j}|^2<\infty\right\}.
\]
Each \(u_j\) is a unit vector in \(H_j\), since \(e_j\perp H_{j-1}\).
As \(A\) leaves \(H_{j-1}\) invariant, the mixed terms in
\(\ip{Au_j}{u_j}\) vanish. Induction in \eqref{eq:recursion} then gives
\[
 \ip{Au_j}{u_j}
 =m_{j-1}\cos^2\theta_j+\lambda_j\sin^2\theta_j=m_j .
\]

\begin{lemma}\label{lem:domains}
The vectors \(u_j\) converge to a unit vector \(u\), with
\(\norm{u-u_j}=O(n_{j+1}^{-1})\). Let \(J=2P_u-I\) and
\(B=JAJ\) on \(J\Dom(A)\). The operators \(A\) and \(B\) have compact
resolvent and satisfy \eqref{eq:fractional-domains}. For their form sum
\(C=A\fsum B\), one has
\begin{equation}\label{eq:domains-eigen}
 \Dom(A)\cap\Dom(B)=\Dom(A)\cap u^\perp,\qquad
 Cu=2m_*u,\qquad m_*:=\norm{A^{1/2}u}^2=\lim_{j\to\infty}m_j .
\end{equation}
\end{lemma}

\begin{proof}
By construction, \(\norm{u_j-u_{j-1}}=2\sin(\theta_j/2)\le\theta_j\).
Since \(n_{k+1}\ge 2n_k\), the tail \(\sum_{k>j}\theta_k\) is at most
\(\pi/(4n_{j+1})\). Thus \((u_j)\) has a norm limit \(u\) with the
stated tail bound, and \(\norm{u}=1\). The bound
\(0\le m_j-m_{j-1}\le\pi^3/(64n_j)\) shows that \((m_j)\) is bounded.
Since \(m_j\) is nondecreasing and \(n_j\) is strictly increasing,
the eigenvalues \(\lambda_j\) increase, and \(\lambda_j\sim\pi n_j\).

To find the regularity of \(u\), note that each step after the \(j\)th
multiplies the \(j\)th coordinate by a cosine. More generally, writing
\(P_{H_j}\) for the orthogonal projection onto \(H_j\), we obtain
\[
 P_{H_j}u=p_j u_j,\qquad p_j:=\prod_{k>j}\cos\theta_k .
\]
Indeed, the identity holds for the projection of \(u_\ell\), \(\ell>j\),
with the product truncated at \(k=\ell\). Passing to the limit proves
the formula. Since \(0\le1-\cos\theta_k\le\theta_k^2/2\) and
\(\sum_k\theta_k^2<\infty\), the products are positive and \(p_j\to1\).
It follows that for \(j\ge1\),
\[
 \ip{u}{e_j}=p_j\sin\theta_j\sim\frac{\pi}{8n_j}.
\]
For \(0<s<1\), the series \(\sum_j\lambda_j^{2s}|\ip{u}{e_j}|^2\)
converges by comparison with \(\sum_{j\ge1}n_j^{-2(1-s)}\).
For \(s=1\) its summands tend to \(\pi^4/64\). Thus \(u\) belongs to
\(\Dom(A^s)\) for every \(0<s<1\), whereas \(u\notin\Dom(A)\).
In particular, \(u\in\Dom(A^{1/2})\), and
\[
 p_j^2m_j=\norm{A^{1/2}P_{H_j}u}^2
         =\sum_{k=0}^j\lambda_k|\ip{u}{e_k}|^2
         \longrightarrow \norm{A^{1/2}u}^2.
\]
Since \(p_j\to1\), this proves the assertion about \(m_*\).

The reflection \(J\) is a self-adjoint unitary, and spectral calculus
gives \(\Dom(B^s)=J\Dom(A^s)\) and \(B^s=JA^sJ\) there.
For \(0<s<1\), both \(x\) and \(P_ux\) belong to \(\Dom(A^s)\)
whenever \(x\in\Dom(A^s)\). Hence \(Jx=2P_ux-x\) belongs to the
same domain. Applying \(J^2=I\) gives equality in
\eqref{eq:fractional-domains}. At order one, for \(x\in\Dom(A)\),
the condition \(Jx\in\Dom(A)\) is equivalent to
\(2\ip{x}{u}u=x+Jx\in\Dom(A)\). As \(u\notin\Dom(A)\), this holds
exactly when \(x\perp u\).

Write \(V=\Dom(A^{1/2})=\Dom(B^{1/2})\), and on \(V\) put
\(a[y,z]=\ip{A^{1/2}y}{A^{1/2}z}\). The form of \(C\) is
\[
 c[y,z]=a[y,z]+a[Jy,Jz] .
\]
Since \(Ju=u\) and \(z+Jz=2\ip{z}{u}u\), this gives
\(c[u,z]=2m_*\ip{u}{z}\) for every \(z\in V\).
The representation theorem for closed forms now yields \(u\in\Dom(C)\)
and \(Cu=2m_*u\). Finally, the diagonal entries of \((I+A)^{-1}\) tend
to zero, so truncation gives finite-rank approximations in operator
norm. Conjugation by \(J\) gives the same conclusion for \((I+B)^{-1}\).
\end{proof}

\begin{lemma}\label{lem:perp}
For every \(y\in u^\perp\) and every \(T>0\),
\[
 \sup_{|t|\le T}\norm{U_n(t)y-\e^{-\ii tC}y}\longrightarrow0 .
\]
\end{lemma}

\begin{proof}
We first identify a dense subspace of \(u^\perp\) on which both
factors can be differentiated. Set \(E=\Dom(C)\cap u^\perp\).
The eigenvector identity in \eqref{eq:domains-eigen} and the
self-adjointness of \(C\) imply that \(u^\perp\) reduces \(C\).
If \(y\in E\) and \(z\in V\cap u^\perp\), then \(Jy=-y\) and \(Jz=-z\),
so \(2a[y,z]=c[y,z]=\ip{Cy}{z}\). For general \(z\in V\), apply this
identity to \(z-P_uz\in V\cap u^\perp\). Since \(Cy\perp u\), adding
the contribution from \(P_uz\) gives
\[
 2a[y,z]=\ip{Cy+2a[y,u]u}{z}\qquad (z\in V).
\]
The representation theorem applied to \(a\) gives \(y\in\Dom(A)\)
and \(Ay=Cy/2+a[y,u]u\). Since \(Jy=-y\), also \(y\in\Dom(B)\).
Applying \(-J\) to the expression for \(Ay\) yields
\(By=Cy/2-a[y,u]u\). Conversely, for
\(y\in\Dom(A)\cap\Dom(B)\) we have \(y\perp u\) by
\eqref{eq:domains-eigen}, and \(c[y,z]=\ip{Ay+By}{z}\) for every
\(z\in V\). It follows that
\[
 E=\Dom(A)\cap\Dom(B),\qquad Cy=Ay+By\quad(y\in E).
\]
To see that the intersection is dense in \(u^\perp\), observe
that for each \(y\in u^\perp\) the spectral truncations
\(\mathbf{1}_{[0,R]}(C)y\) belong to \(E\) and converge to \(y\) as
\(R\to\infty\).

Equip \(E\) with the graph norm \(\norm{y}_E=\norm{y}+\norm{Cy}\).
The preceding expressions for \(Ay\) and \(By\) control both by this
norm. Indeed, \(2a[y,y]=\ip{Cy}{y}\), and Cauchy--Schwarz gives
\[
 |a[y,u]|\le\sqrt{m_*a[y,y]}
       \le\sqrt{m_*/2}\,(\norm{Cy}\,\norm{y})^{1/2}.
\]
Consequently there is a constant \(M\) such that
\(\norm{Ay}+\norm{By}+\norm{Cy}\le M\norm{y}_E\) for \(y\in E\).

Write \(F(h)=\e^{-\ii hA}\e^{-\ii hB}\), \(S(h)=\e^{-\ii hC}\), and
\(G(h)=(F(h)-S(h))/h\) for \(h\ne0\). For \(y\in E\), the identity
\[
 (F(h)-I)y=\e^{-\ii hA}(\e^{-\ii hB}-I)y+(\e^{-\ii hA}-I)y
\]
gives \((F(h)-I)y/h\to-\ii(Ay+By)=-\ii Cy\), which is also the
derivative of \(S(h)y\) at zero. Thus \(G(h)y\to0\). By
\(\lvert\e^{-\ii h\lambda}-1\rvert\le|h\lambda|\) and unitarity,
\(\norm{G(h)y}\le\norm{Ay}+\norm{By}+\norm{Cy}\le M\norm{y}_E\).
For any compact \(K\subset E\), cover \(K\) by finitely many
\(E\)-balls of radius \(\varepsilon\) with centers in \(K\).
Convergence at the centers and the bound \(M\varepsilon\) for the
variation on each ball give \(\sup_{z\in K}\norm{G(h)z}\to0\).

For \(y\in E\), the orbit \(s\mapsto S(s)y\) stays in \(u^\perp\), and
both \(S(s)y\) and \(CS(s)y=S(s)Cy\) are continuous in \(s\).
Thus \(K_y=\{S(s)y:|s|\le T\}\) is compact in \(E\).
For \(0<|t|\le T\), set \(h=t/n\). Telescoping in the stated factor
order gives
\[
 F(h)^ny-S(t)y
  =h\sum_{r=0}^{n-1}F(h)^{n-1-r}G(h)S(rh)y .
\]
All vectors \(S(rh)y\) belong to \(K_y\), and each left factor is
unitary. Hence
\[
 \sup_{|t|\le T}\norm{U_n(t)y-S(t)y}
 \le T\sup_{0<|h|\le T/n}\ \sup_{z\in K_y}\norm{G(h)z}
 \longrightarrow0 ,
\]
where the error at \(t=0\) is zero. Finally, if \(x\in u^\perp\) and
\(y\in E\), replacing \(y\) by \(x\) changes the error by at most
\(2\norm{x-y}\), uniformly in \(n\) and \(t\). Density of \(E\) gives
the conclusion.
\end{proof}

\section{Resonance and convergence along subsequences}\label{sec:product}

Let \(J_j=2P_{u_j}-I\) on \(\HH\), and let \(A_j\) be the restriction
of \(A\) to \(H_j\). Since \(B=JAJ\) and \(J^2=I\), we have
\[
 \e^{-\ii tB/N}=J\e^{-\ii tA/N}J,\qquad
 U_N(t)=(\e^{-\ii tA/N}J)^{2N}.
\]
Replacing \(J\) by \(J_j\) leaves \(H_j\) invariant at every step.
For a unit vector \(w\in H_j\), this gives the finite-dimensional
approximation
\begin{equation}\label{eq:freeze}
 \norm{U_N(t)u-(\e^{-\ii tA_j/N}J_j)^{2N}w}
 \le 8N\norm{u-u_j}+\norm{u-w}.
\end{equation}
Here \(J_j\) in the product on \(H_j\) denotes its restriction.
To verify the bound, observe that
\((P_u-P_{u_j})x=\ip{x}{u}(u-u_j)+\ip{x}{u-u_j}u_j\), so
\(\norm{J-J_j}\le4\norm{u-u_j}\). For unitaries \(S,R\),
\[
 S^k-R^k=\sum_{q=0}^{k-1}S^{k-1-q}(S-R)R^q,
 \qquad \norm{S^k-R^k}\le k\norm{S-R}.
\]
Use \(S=\e^{-\ii tA/N}J\), \(R=\e^{-\ii tA/N}J_j\), and \(k=2N\).
The estimate for the initial vectors follows from
\(\norm{R^{2N}(u-w)}=\norm{u-w}\).

We also need an error bound for products of bounded skew-adjoint
operators \(X_1,\ldots,X_p\). For every positive integer \(N\),
\begin{equation}\label{eq:bounded-product}
 \left\|\left(\prod_{\ell=1}^p\e^{X_\ell/N}\right)^N-
             \exp\!\left(\sum_{\ell=1}^p X_\ell\right)\right\|
 \le \frac1N\left(\sum_{\ell=1}^p\norm{X_\ell}\right)^2 .
\end{equation}
Indeed, set \(F(h)=\prod_{\ell=1}^p\e^{hX_\ell}\),
\(G(h)=\exp(h\sum_\ell X_\ell)\), and \(b=\sum_\ell\norm{X_\ell}\).
Then \(F(0)=G(0)=I\) and \(F'(0)=G'(0)=\sum_\ell X_\ell\).
In the product rule for \(F''(h)\), differentiating one factor twice
contributes at most \(\sum_\ell\norm{X_\ell}^2\) in norm, and
differentiating two distinct factors contributes at most
\(2\sum_{\ell<r}\norm{X_\ell}\norm{X_r}\). All undifferentiated
exponentials are unitary for real \(h\). Thus \(\norm{F''(h)}\le b^2\),
and \(\norm{G''(h)}\le b^2\) follows directly. Taylor's formula with
integral remainder gives \(\norm{F(1/N)-G(1/N)}\le b^2/N^2\).
Telescoping the \(N\) powers proves \eqref{eq:bounded-product}.

We next compute what happens when the number of steps \(N\) lies within
a bounded distance of \(tn_j\). At this scale the phase at \(e_j\)
contains a factor \(-1\) in each step. Combining that sign with the
reflection \(J_j\) produces the rotation responsible for divergence.

\begin{lemma}\label{lem:rotation}
Fix \(t>0\). Let \(N=N(j)\) be positive integers for which
\(d_j=tn_j-N\) is bounded, and put \(\rho_j=N/n_j\).
On the plane \(M_j=\operatorname{span}\{u_{j-1},e_j\}\), define \(T_j\)
in the ordered orthonormal basis \((u_{j-1},e_j)\) by
\[
 T_j=
 \begin{pmatrix}
  0&\pi\rho_j/2\\
  -\pi\rho_j/2&-2\pi\ii d_j
 \end{pmatrix}.
\]
Then, as \(j\to\infty\),
\begin{equation}\label{eq:reduction}
 U_N(t)u=\e^{-2\ii t m_{j-1}}\e^{T_j}u_{j-1}+o(1).
\end{equation}
The remainder tends to zero in the norm of \(\HH\).
\end{lemma}

\begin{proof}
Write \(v=u_{j-1}\), \(f=e_j\), \(m=m_{j-1}\), and \(M=M_j\).
On \(H_j=H_{j-1}\oplus\mathbb C f\), define the self-adjoint operator
\(D\) by \(D|_{H_{j-1}}=tA_{j-1}\) and \(Df=(tm+\pi d_j)f\).
The identity \(t\lambda_j=tm+\pi d_j+\pi N\) gives
\[
 \e^{-\ii tA_j/N}=\e^{-\ii D/N}(I-2P_f).
\]
Indeed, the two sides agree on \(H_{j-1}\), and on \(f\) the extra
factor is \(\e^{-\ii\pi}=-1\).

Set \(Q=2P_M-I\), where \(P_M\) is the orthogonal projection onto \(M\).
In the ordered basis \((v,f)\), \(u_j=\cos(\theta_j)v+\sin(\theta_j)f\).
Thus on \(M\),
\[
 [(I-2P_f)J_j]_{(v,f)}
 =\begin{pmatrix}1&0\\0&-1\end{pmatrix}
  \begin{pmatrix}
   \cos(2\theta_j)&\sin(2\theta_j)\\
   \sin(2\theta_j)&-\cos(2\theta_j)
  \end{pmatrix}
 =\begin{pmatrix}
   \cos(2\theta_j)&\sin(2\theta_j)\\
   -\sin(2\theta_j)&\cos(2\theta_j)
  \end{pmatrix}.
\]
On \(H_j\ominus M\), the same product is \(-I\).
Let \(K\) vanish on \(H_j\ominus M\) and have matrix
\[
 K|_M=2N\theta_j
 \begin{pmatrix}0&1\\-1&0\end{pmatrix},
 \qquad 2N\theta_j=\pi\rho_j/4 .
\]
It follows that \((I-2P_f)J_j=\e^{K/N}Q\). To compute two consecutive
steps, use \(Q^2=I\), \(Q\e^{-\ii D/N}Q=\e^{-\ii QDQ/N}\), and
\(Q\e^{K/N}Q=\e^{K/N}\). This gives
\[
 (\e^{-\ii tA_j/N}J_j)^2
 =\e^{-\ii D/N}\e^{K/N}\e^{-\ii QDQ/N}\e^{K/N}.
\]
Apply \eqref{eq:bounded-product} to these four factors, with
\(L=-\ii(D+QDQ)+2K\). Since \(\norm{QDQ}=\norm{D}\),
\begin{equation}\label{eq:uniform-error}
 \norm{(\e^{-\ii tA_j/N}J_j)^{2N}-\e^L}
 \le \frac{(2\norm{D}+2\norm{K})^2}{N}=o(1).
\end{equation}
In fact, \(\rho_j=t-d_j/n_j\to t\), so \(N\sim tn_j\) and
\(\norm{K}=\pi\rho_j/4\) stays bounded. Moreover,
\(\norm{D}=\max\{t\lambda_{j-1},|tm+\pi d_j|\}=O(1+n_{j-1})\),
since \((m_j)\) and \((d_j)\) are bounded. Hence the right-hand side
tends to zero by \(n_j=n_{j-1}^3\) for \(j\ge2\). These bounds are
for fixed \(t>0\) and a fixed bound on \(|d_j|\).

For \(x\in M\), one has \(Qx=x\) and
\((D+QDQ)x=(I+Q)Dx=2P_M Dx\). Thus \(M\) is invariant under \(L\).
Here \(Dv\in H_{j-1}\) and \(\ip{Dv}{v}=tm\), whereas
\(Df=(tm+\pi d_j)f\). In the basis \((v,f)\), the compression
\(P_M D|_M\) is therefore diagonal with entries \(tm\) and
\(tm+\pi d_j\). Inserting the matrix for \(K\) gives
\(L|_M=-2\ii tm I_M+T_j\), and hence
\(\e^L v=\e^{-2\ii tm}\e^{T_j}v\).

It remains to return to the original operators and initial vector.
By \eqref{eq:freeze} with \(w=v\) and Lemma~\ref{lem:domains}, the
error of this replacement is
\[
 8N\norm{u-u_j}+\norm{u-u_{j-1}}
 =O\!\left(\frac{N}{n_{j+1}}+\frac1{n_j}\right)=o(1).
\]
Combining this bound with \eqref{eq:uniform-error} proves
\eqref{eq:reduction}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and of \eqref{eq:survival}--\eqref{eq:adjacent}]
Write \(m_*=\norm{A^{1/2}u}^2\). By Lemma~\ref{lem:domains},
\(m_j\to m_*\) and \(\e^{-\ii tC}u=\e^{-2\ii t m_*}u\).

\smallskip\noindent
\emph{A convergent subsequence on the whole space.}
We choose the number of steps large enough to approximate the evolution
on \(H_j\), while keeping the accumulated error from replacing \(J\) by
\(J_j\) small. Set \(k_j=\lfloor n_j^{5/2}\rfloor\). On \(H_j\), put
\(B_j=J_jA_jJ_j\). Since \(J_ju_j=u_j\) and \(I+J_j=2P_{u_j}\),
\[
 (A_j+B_j)u_j=2P_{u_j}A_ju_j=2m_ju_j.
\]
The two bounded operators have the same norm \(\lambda_j\), and
unitary conjugation gives
\[
 (\e^{-\ii tA_j/N}J_j)^{2N}
   =(\e^{-\ii tA_j/N}\e^{-\ii tB_j/N})^N .
\]
For \(N=k_j\), estimate
\eqref{eq:freeze} with \(w=u_j\), followed by
\eqref{eq:bounded-product} on \(H_j\), therefore gives
\[
 \sup_{|t|\le T}\norm{U_{k_j}(t)u-\e^{-2\ii tm_j}u_j}
 \le (8k_j+1)\norm{u-u_j}+\frac{4T^2\lambda_j^2}{k_j}.
\]
The first term is \(O(k_j/n_{j+1})=O(n_j^{-1/2})\) by
Lemma~\ref{lem:domains} and \(n_{j+1}=n_j^3\). The second is
\(O_T(n_j^{-1/2})\) because \(\lambda_j=O(n_j)\). For \(|t|\le T\),
\[
 \norm{\e^{-2\ii t m_j}u_j-\e^{-\ii tC}u}
 \le \norm{u_j-u}+2T|m_j-m_*|\longrightarrow0.
\]
This proves locally uniform convergence on \(u\) along \((k_j)\).
Every \(x\) has the form \(x=\alpha u+y\), \(y\perp u\).
Lemma~\ref{lem:perp} gives locally uniform convergence on \(y\) along
the full sequence. By linearity the same \((k_j)\) works for every
\(x\) and every \(T>0\).

\smallskip\noindent
\emph{Complete transfer at time one.}
Take \(t=1\) and \(N=n_j\). Then \(d_j=0\) and \(\rho_j=1\).
In the basis \((u_{j-1},e_j)\) the matrix \(T_j\) from
Lemma~\ref{lem:rotation} generates a rotation by \(-\pi/2\) at time
one, so \(\e^{T_j}u_{j-1}=-e_j\). By \eqref{eq:reduction},
\begin{equation}\label{eq:last-mode}
 U_{n_j}(1)u=-\e^{-2\ii m_{j-1}}e_j+o(1).
\end{equation}
For each \(z\in\HH\), the coordinates \(\ip{e_j}{z}\) tend to zero.
The phases on the right of \eqref{eq:last-mode} have modulus one, so
\(U_{n_j}(1)u\rightharpoonup0\). Since both \(U_{n_j}(1)u\) and
\(\e^{-\ii C}u\) have norm one,
\[
 \norm{U_{n_j}(1)u-\e^{-\ii C}u}^2
 =2-2\operatorname{Re}\ip{U_{n_j}(1)u}{\e^{-\ii C}u}
 \longrightarrow 2.
\]

\smallskip\noindent
\emph{Failure of weak convergence at every nonzero time.}
For example, at \(t=2\) the choice \(N=2n_j\) gives \(d_j=0\)
and \(\rho_j=2\). The matrix exponential \(\e^{T_j}\) then rotates the plane
by \(-\pi\), so \(\e^{T_j}u_{j-1}=-u_{j-1}\) has zero \(e_j\)-component.
We therefore test two consecutive step counts near \(tn_j\). Fix \(t>0\).
The fractional parts \(\{tn_j\}\) lie in \([0,1]\), so
along some subsequence they converge to a number \(a\in[0,1]\).
All limits in the next calculation are taken along this subsequence.
For each \(r\in\{1,2\}\), let \(N_{j,r}=\lfloor tn_j\rfloor+r\).
With \(N=N_{j,r}\), the parameters of Lemma~\ref{lem:rotation} satisfy
\[
 d_j=\{tn_j\}-r\longrightarrow a-r,\qquad
 \rho_j=N_{j,r}/n_j\longrightarrow t .
\]
To compute the \(e_j\)-component, put
\(\omega_j=(\rho_j^2/4+d_j^2)^{1/2}\) and
\(S_j=T_j+\pi\ii d_j I\) on \(\operatorname{span}\{u_{j-1},e_j\}\).
The matrix in Lemma~\ref{lem:rotation} gives
\(S_j^2=-\pi^2\omega_j^2 I\). Splitting its exponential series into even and
odd powers yields
\[
 \e^{T_j}
 =\e^{-\pi\ii d_j}\left(\cos(\pi \omega_j)I+
                 \frac{\sin(\pi \omega_j)}{\pi \omega_j}S_j\right).
\]
Here \(\omega_j>0\), and the \(e_j\)-component of \(S_j u_{j-1}\) is
\(-\pi\rho_j/2\). Taking absolute values in \eqref{eq:reduction} gives
\begin{equation}\label{eq:transfer}
 \lim_{j\to\infty}|\ip{U_{N_{j,r}}(t)u}{e_j}|
 =\frac{t}{2R_r}|\sin(\pi R_r)|,\qquad
 R_r=\sqrt{(t/2)^2+(r-a)^2}.
\end{equation}
By~\eqref{eq:reduction}, the distance from \(U_{N_{j,r}}(t)u\) to
the plane spanned by \(u_{j-1}\) and \(e_j\) tends to zero. These
vectors are orthonormal, so Pythagoras and unitarity give
\[
 |\ip{U_{N_{j,r}}(t)u}{u_{j-1}}|^2
   +|\ip{U_{N_{j,r}}(t)u}{e_j}|^2=1+o(1).
\]
Replacing \(u_{j-1}\) by \(u\) changes the first inner product by at
most \(\norm{u-u_{j-1}}\to0\). Thus~\eqref{eq:transfer} gives
\begin{equation}\label{eq:return-limit}
 \lim_{j\to\infty}s_{N_{j,r}}(t)
 =1-\frac{t^2}{4R_r^2}\sin^2(\pi R_r).
\end{equation}
At \(t=1\) the fractional parts vanish along the full sequence.
Taking \(a=0\) and \(r=1\) gives \(N_{j,1}=n_j+1\) and
\(R_1=\sqrt5/2\), which proves~\eqref{eq:adjacent}.

For every \(t>0\), at least one of the two limits
in~\eqref{eq:return-limit} is strictly less than one. Indeed,
\[
 0<R_2-R_1=\frac{3-2a}{R_2+R_1}<1,
\]
because \(R_r>r-a\ge0\) for \(r=1,2\). Hence \(R_1\) and \(R_2\)
cannot both be integers. On the other hand, the convergence along
\((k_j)\) gives \(s_{k_j}(t)\to1\), and \(s_n(t)\le1\) by unitarity.
This proves~\eqref{eq:survival} for \(t>0\).

For \(t<0\), let \(\Gamma\) be coordinatewise complex conjugation.
The diagonal entries of \(A\) and the coordinates of \(u\) are real.
Thus \(\Gamma u=u\), \(\Gamma J\Gamma=J\), and
\(\Gamma\e^{-\ii sA}\Gamma=\e^{\ii sA}\) for real \(s\). Applying
these identities to \(U_n(t)=(\e^{-\ii tA/n}J)^{2n}\) gives
\(\Gamma U_n(t)u=U_n(-t)u\). Consequently \(s_n(-t)=s_n(t)\),
which proves~\eqref{eq:survival} for negative times as well.

If \(U_n(t)u\) had a weak limit at any \(t\ne0\), the scalar
sequence \(\ip{U_n(t)u}{u}\) would converge, and so would its squared
modulus \(s_n(t)\). This contradicts~\eqref{eq:survival}.

Finally fix \(t\ne0\) and write \(x=\alpha u+y\), \(y\perp u\).
If \(\alpha=0\), Lemma~\ref{lem:perp} gives norm convergence. If
\(\alpha\ne0\), a weak limit for \(U_n(t)x\), together with the norm
limit for \(U_n(t)y\), would give a weak limit for
\(U_n(t)u=\alpha^{-1}(U_n(t)x-U_n(t)y)\). This proves the
characterization in part~\textup{(1)}.
\end{proof}

For any prescribed \(t_0>0\), the operators \(A/t_0\) and \(B/t_0\)
give at time \(t_0\) exactly the original products at time one. Their
form sum is \(C/t_0\), since their sum form is \(c/t_0\). Multiplication
by a positive scalar preserves every fractional domain, so
\eqref{eq:last-mode} gives the same weakly null subsequence at the
prescribed time.

\section{Dynamical decoupling of a single qubit}\label{sec:qubit}

For a nonnegative Hamiltonian, Arenz, Burgarth, Facchi, and
Hillier~\cite[Problem~4.5]{ABFH} ask whether uniform dynamical decoupling
is equivalent to density of the intersection of the form domains of all
conjugated Hamiltonians. Their Definition~2.2 requires every decoupling
cycle to converge strongly, locally uniformly in time, to the same
unitary group acting on the environment alone. Periodic spin echo can
fail for a Hamiltonian unbounded below~\cite{BFFH}. Here we show that
even for a nonnegative Hamiltonian with a common dense form domain,
a fixed cycle can fail in a way observable on the qubit alone.

Write \(\lvert0\rangle,\lvert1\rangle\) for the standard basis of
\(\mathbb C^2\) and \(\lvert\pm\rangle=(\lvert0\rangle\pm
\lvert1\rangle)/\sqrt2\).

\begin{corollary}\label{cor:qubit}
Let \(A,B,u\) be the operators and vector constructed in
Section~\ref{sec:operators}. The nonnegative
Hamiltonian \(H=A\oplus B\) on \(\mathbb C^2\otimes\HH\) has a common
dense form domain for all its Pauli conjugates. There is a Pauli
cycle such that, for every \(t\ne0\), the joint evolution after
\(n\) cycles in total time \(t\) has no weak limit on
\(\lvert0\rangle\otimes u\) as \(n\to\infty\).

Prepare the qubit in \(\lvert+\rangle\) and the environment in a
unit vector \(x\in\HH\). For the same cycle and each \(t\ne0\), the probability
\(q_n(t;x)\) of finding the qubit in \(\lvert+\rangle\) converges
as \(n\to\infty\) exactly when \(x\perp u\). For \(x=u\),
\begin{equation}\label{eq:readout}
 q_n(t;u)=s_n(-t/2).
\end{equation}
\end{corollary}

\begin{proof}
As in \cite[Example~3.2]{ABFH}, identify
\(\mathbb C^2\otimes\HH\) with \(\HH\oplus\HH\) via
\((a,b)^{\mathsf T}\otimes x\mapsto(ax,bx)\).
Let \(I,X,Y,Z\) be the identity and the three Pauli matrices, and put
\[
 \mathcal P=\{\omega P:\ \omega\in\{1,-1,\ii,-\ii\},\
                       P\in\{I,X,Y,Z\}\}.
\]
This is a decoupling set in the sense of \cite[Definition~2.1]{ABFH}.
Indeed, \(I,X,Y,Z\) span the space of \(2\times2\) matrices.
Conjugation by \(\mathcal P\) fixes \(I\). For each of \(X,Y,Z\),
two of \(I,X,Y,Z\) commute with it and the other two anticommute.
The scalar phases cancel in conjugation. Consequently
\[
 \frac1{16}\sum_{v\in\mathcal P}vMv^*
       =\frac{\operatorname{tr}M}{2}I
       \qquad(M\in\mathbb C^{2\times2}).
\]

Let \(v\in\mathcal P\) act on the qubit factor by \(v\otimes I_{\HH}\).
The eight diagonal elements preserve both summands of \(H\), while
the eight antidiagonal elements interchange them. Thus each conjugate
is either \(A\oplus B\) or \(B\oplus A\). Both have form domain
\(V\oplus V\), where \(V=\Dom(A^{1/2})=\Dom(B^{1/2})\) is dense
in \(\HH\).

Choose a cycle that visits every group element once and whose ordered
product has the eight diagonal conjugations on the left and the eight
antidiagonal conjugations on the right. The equal number of visits makes
this a decoupling cycle by \cite[Definition~2.1]{ABFH}. For \(n\)
cycles at total time \(t\), each time step is \(\tau=t/(16n)\).
Using the convention \(\e^{\ii\tau H}\) of~\cite{ABFH}, the first block
of the repeated cycle is
\[
 W:=\left[(\e^{\ii\tau A})^8(\e^{\ii\tau B})^8\right]^n
  =\bigl(\e^{\ii t A/(2n)}\e^{\ii t B/(2n)}\bigr)^n=U_n(-t/2).
\]
In the second block the roles of \(A\) and \(B\) are reversed.
Since \(JAJ=B\) and \(JBJ=A\), that block is \(JWJ\).
The product therefore takes \(\lvert0\rangle\otimes u\) to
\(\lvert0\rangle\otimes Wu\). A weak limit would give a weak limit
for \(Wu\), which Theorem~\ref{thm:main} excludes whenever \(t\ne0\).
This proves the failure of uniform dynamical decoupling. For this
initial state the qubit is always found in \(\lvert0\rangle\) at
the end of the cycles.

To see what a qubit measurement can detect, start the environment
in \(u\) and let \(\psi=(a,b)^{\mathsf T}\) be any unit qubit vector.
Since \(Ju=u\) and \(J=2P_u-I\), we have
\begin{align*}
 (W\oplus JWJ)(\psi\otimes u)
   &=(aWu,bJWu)\\
   &=\psi\otimes P_uWu+Z\psi\otimes(I-P_u)Wu .
\end{align*}
Here \(Z=\operatorname{diag}(1,-1)\). The two environment vectors
on the right are orthogonal. Their squared norms are \(p_n(t):=\norm{P_uWu}^2=s_n(-t/2)\) and
\(1-p_n(t)\). Thus the cross terms vanish upon tracing out the
environment. By linearity, the reduced evolution of any qubit
density matrix \(\rho\) is
\begin{equation}\label{eq:channel}
 \Phi_{n,t}(\rho)=p_n(t)\rho+(1-p_n(t))Z\rho Z .
\end{equation}
For the input \(\lvert+\rangle\), the two terms in~\eqref{eq:channel}
correspond to orthogonal states, since \(Z\lvert+\rangle=\lvert-\rangle\).
Hence \(q_n(t;u)=p_n(t)\), proving~\eqref{eq:readout}.

For a general unit vector \(x\) of the environment, write
\(x=\alpha u+y\) with \(y\perp u\). For the input \(\lvert+\rangle\otimes x\), the component
of the output along \(\lvert-\rangle\) is the environment vector
\[
 \frac{Wx-JWJx}{2}
   =\alpha(I-P_u)Wu+P_uWy ,
\]
since \(Jx=\alpha u-y\). The two terms are orthogonal, so
\[
 1-q_n(t;x)=|\alpha|^2(1-p_n(t))+\norm{P_uWy}^2 .
\]
By Lemma~\ref{lem:perp}, \(Wy\to\e^{\ii tC/2}y\in u^\perp\).
Hence the last term tends to zero. Since \(p_n(t)\) has no limit
for \(t\ne0\) by~\eqref{eq:survival}, \(q_n(t;x)\) converges if
and only if \(\alpha=0\), in which case its limit is one.
\end{proof}

At total time \(t=2\) with the environment initially in \(u\),
\eqref{eq:readout} gives \(q_n(2;u)=s_n(-1)=s_n(1)\). Thus
\[
 \lim_{j\to\infty}q_{n_j}(2;u)=0,\qquad
 \lim_{j\to\infty}q_{n_j+1}(2;u)=1-\tfrac{1}{5}\sin^2(\pi\sqrt5/2),
 \qquad \lim_{j\to\infty}q_{k_j}(2;u)=1 .
\]
By~\eqref{eq:channel}, the two extreme limits give, for every qubit state \(\rho\),
\[
 \lim_{j\to\infty}\Phi_{k_j,2}(\rho)=\rho,\qquad
 \lim_{j\to\infty}\Phi_{n_j,2}(\rho)=Z\rho Z .
\]
Thus, with the initial state, the pulse order and the total time
all fixed, the limiting operation is the identity along one
subsequence and a phase flip along another. For a qubit prepared
in \(\lvert+\rangle\), the two limiting states are orthogonal.

\section*{Declarations}

\noindent\textbf{Funding.}
Carlos Lizama was supported by the Agencia Nacional de Investigaci\'on y
Desarrollo (ANID), Chile, through FONDECYT grant 1260057.
Daniel Kmita was supported in part by the Coordena\c{c}\~ao de
Aperfei\c{c}oamento de Pessoal de N\'ivel Superior -- Brasil (CAPES) --
Finance Code 001.

\smallskip
\noindent\textbf{Competing interests.}
The authors have no competing interests to declare.

\smallskip
\noindent\textbf{AI declaration.}
OpenAI's ChatGPT assisted in developing the counterexample and checking
the arguments. Its mathematical contributions included assistance with
the proof of divergence at every nonzero time, the characterization
of the subspace of convergence, the survival probability argument,
and the application to dynamical decoupling, including the reduced
qubit dynamics. Carlos Lizama directed
the revision. ChatGPT also assisted with literature searches and with
drafting and editing the manuscript.


\begin{thebibliography}{99}

\bibitem{ABFH}
Arenz, C., D. Burgarth, P. Facchi, and R. Hillier.
``Dynamical decoupling of unbounded Hamiltonians.''
\emph{J. Math. Phys.} 59, no.~3 (2018): 032203.
\url{https://doi.org/10.1063/1.5016495}.

\bibitem{BGLS}
Becker, S., N. Galke, L. van Luijk, and R. Salzmann.
``Convergence rates for the Trotter splitting for unbounded operators.''
\emph{Found. Comput. Math.} 26, no.~4 (2026): 2471--2524.
\url{https://doi.org/10.1007/s10208-025-09730-w}.

\bibitem{BFFH}
Burgarth, D., P. Facchi, M. Fraas, and R. Hillier.
``Non-Markovian noise that cannot be dynamically decoupled by periodic spin
echo pulses.'' \emph{SciPost Phys.} 11, no.~2 (2021): 027.
\url{https://doi.org/10.21468/SciPostPhys.11.2.027}.

\bibitem{Chernoff}
Chernoff, P.~R.
\emph{Product Formulas, Nonlinear Semigroups, and Addition of Unbounded
Operators}. Mem. Amer. Math. Soc., no.~140.
Providence, RI: American Mathematical Society, 1974.
\url{https://doi.org/10.1090/memo/0140}.

\bibitem{ENZ}
Exner, P., H. Neidhardt, and V.~A. Zagrebnov.
``Remarks on the Trotter--Kato product formula for unitary groups.''
\emph{Integral Equations Operator Theory} 69, no.~4 (2011): 451--478.
\url{https://doi.org/10.1007/s00020-011-1867-2}.

\bibitem{FPV}
Facchi, P., F. Perrini, and V. Viesti.
``Slow convergence of Trotter decomposition for rotations.''
\emph{Ann. Physics} 491 (2026): 170539.
\url{https://doi.org/10.1016/j.aop.2026.170539}.

\bibitem{Goldstein}
Goldstein, J.~A.
``Some counterexamples involving selfadjoint operators.''
\emph{Rocky Mountain J. Math.} 2, no.~1 (1972): 143--149.
\url{https://doi.org/10.1216/RMJ-1972-2-1-143}.

\bibitem{Ichinose}
Ichinose, T.
``A product formula and its application to the Schr\"odinger equation.''
\emph{Publ. Res. Inst. Math. Sci.} 16, no.~2 (1980): 585--600.
\url{https://doi.org/10.2977/prims/1195187217}.

\bibitem{JL}
Johnson, G.~W., and M.~L. Lapidus.
\emph{The Feynman Integral and Feynman's Operational Calculus}.
Oxford Mathematical Monographs. Oxford: Oxford University Press, 2000.
\url{https://doi.org/10.1093/oso/9780198535744.001.0001}.

\bibitem{Kato}
Kato, T.
``\href{https://zbmath.org/3721567}{Trotter's product formula for an
arbitrary pair of self-adjoint contraction semigroups}.''
In \emph{Topics in Functional Analysis: Essays Dedicated to M.~G.~Krein on
the Occasion of His 70th Birthday}, edited by I. Gohberg and M. Kac,
185--195. Advances in Mathematics: Supplementary Studies, vol.~3.
New York: Academic Press, 1978.

\bibitem{Choquet}
Lapidus, M.~L.
``\href{https://zbmath.org/3822513}{The problem of the Trotter--Lie
formula for unitary groups of operators}.''
In \emph{S\'eminaire Choquet: Initiation \`a l'analyse},
20\textsuperscript{e} ann\'ee (1980/81), expos\'e~17, 1701--1745.
Publications math\'ematiques de l'Universit\'e Pierre et Marie Curie,
vol.~46. Paris, 1982.

\bibitem{Lapidus84}
Lapidus, M.~L. Problem~11 in
``\href{https://www.ams.org/journals/notices/198410/198410FullIssue.pdf\#page=74}
{Problem list: Partial differential operators}.''
\emph{Notices Amer. Math. Soc.} 31, no.~6 (1984): 632--633.

\bibitem{Lapidus}
Lapidus, M.~L.
``Product formula for imaginary resolvents with application to a modified
Feynman integral.'' \emph{J. Funct. Anal.} 63, no.~3 (1985): 261--275.
\url{https://doi.org/10.1016/0022-1236(85)90088-6}.

\bibitem{MS}
Matolcsi, M., and R. Shvidkoy.
``Trotter's product formula for projections.''
\emph{Arch. Math. (Basel)} 81, no.~3 (2003): 309--317.
\url{https://doi.org/10.1007/s00013-003-0537-2}.

\bibitem{Peng}
Peng, X.
``Divergence and sharp cutoffs for the unitary Lie--Trotter product formula.''
\emph{Hexagon} preprint 2612.03385v1 (December 17, 2026), 22~pp.
\url{https://hexagonmath.org/2612.03385v1}.

\bibitem{Trotter}
Trotter, H.~F.
``On the product of semi-groups of operators.''
\emph{Proc. Amer. Math. Soc.} 10, no.~4 (1959): 545--551.
\url{https://doi.org/10.1090/S0002-9939-1959-0108732-6}.

\bibitem{ZNI}
Zagrebnov, V.~A., H. Neidhardt, and T. Ichinose.
\emph{Trotter--Kato Product Formul\ae}. Oper. Theory Adv. Appl., vol.~296.
Cham: Birkh\"auser, 2024.
\url{https://doi.org/10.1007/978-3-031-56720-9}.

\end{thebibliography}
\end{document}